\documentclass[11pt,reqno]{amsart}
\newcommand{\AuthorName}{Alex Example}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=155mm,textheight=238mm,centering]{geometry}
\usepackage{xcolor,booktabs,enumitem,needspace,array,capt-of}
\setlist{itemsep=1pt,topsep=4pt,leftmargin=2em}

\usepackage{etoolbox}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperAuthor}{Márton Hraboczki}
\date{January 1, 2027}

\makeatletter
\def\@maketitle{%
  \thispagestyle{plain}
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}
  \vskip 8pt
  \ifdefempty{\PaperAuthor}{}{{\large\PaperAuthor\par}\vskip 3pt}%
  \ifx\@date\@empty\else{\normalsize\@date\par}\fi
  \endgroup\vskip 7pt}
\def\ps@paper{\ps@plain
  \def\@evenhead{\normalfont\scriptsize\hfil\leftmark{}{}\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\rightmark{}{}\hfil}%
  \let\@mkboth\markboth}
\def\l@section{\@tocline{1}{0pt}{1pc}{2.25em}{}}
\renewcommand{\tocsection}[3]{%
  \makebox[1.45em][r]{\@ifnotempty{#2}{#2.}}\hspace{.8em}#3}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-31pt plus -4pt minus -3pt}{12pt plus 2pt}
  {\normalfont\fontsize{14.8}{18}\selectfont\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-24pt plus -3pt minus -2pt}{8pt}
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright}}
\makeatother
\newcommand{\introhead}[1]{%
  \par\addvspace{24pt plus 3pt minus 2pt}%
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright
   \noindent #1\par}\nobreak\vspace{7pt}\noindent\ignorespaces}
\newcommand{\minorhead}[1]{%
  \par\addvspace{17pt plus 2pt minus 1pt}%
  {\normalfont\large\itshape\raggedright
   \noindent #1\par}\nobreak\vspace{5pt}\noindent\ignorespaces}
\newenvironment{summarytext}
  {\par\begingroup\leftskip=1em\rightskip=1em
   \noindent\textbf{Abstract}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\vspace{11pt}\noindent\normalsize\textbf{AI disclosure}\par\nobreak\vspace{3pt}
   \noindent \AIStatement\par\endgroup}
\newtheoremstyle{result}{12pt}{7pt}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\newtheoremstyle{concept}{12pt}{7pt}{\normalfont}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{concept}
\newtheorem{dfn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{exm}[thm]{Example}
\theoremstyle{result}
\newtheorem{main}{Theorem}

\pretocmd{\section}{\Needspace{10\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\introhead}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\minorhead}{\Needspace{5.5\baselineskip}}{}{}
\AtBeginEnvironment{thebibliography}{\raggedright}
\newcommand{\markresult}[1]{\BeforeBeginEnvironment{#1}{\Needspace{5.7\baselineskip}}}
\forcsvlist{\markresult}{dfn,lem,thm,prop,cor,exm,rem,main}
\BeforeBeginEnvironment{proof}{\Needspace{4.4\baselineskip}}
\usepackage{tikz,bookmark}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{accent}{HTML}{0A5B5B}
\definecolor{grey}{HTML}{425969}
\hypersetup{pdfauthor={\AuthorName},hypertexnames=false,bookmarksnumbered=true,bookmarksdepth=2,bookmarksopen=false,pdflang=en}
\newcommand{\AIStatement}{The proofs and the manuscript were developed using GPT-6.3. Claude was used for critical review and local corrections.}
\newcommand{\topic}[1]{\par\addvspace{7pt}\noindent{\bfseries #1}\enspace\ignorespaces}
\allowdisplaybreaks[2]
\newcommand{\NN}{\mathbb N}

\newcommand{\seq}[1]{\langle #1\rangle}

\newcommand{\inc}{\sqsubseteq}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallbib}{\small\setlength{\itemsep}{4pt}\setlength{\parskip}{0pt}}
\newcommand{\PA}{\mathsf{PA}}
\newcommand{\HA}{\mathsf{HA}}
\newcommand{\CA}[1]{\Pi^1_{#1}\text{-}\mathsf{CA}_0}
\newcommand{\Ta}{\mathsf T_1}
\newcommand{\Tb}{\mathsf T_2}

\newcommand{\Con}{\operatorname{Con}}

\newcommand{\twosame}{\equiv_{\Pi^0_2}}
\newcommand{\ap}{\mathbin{\cdot}}

\newcommand{\running}{Strictly positive proofs and numerical computation}
\hypersetup{pdftitle={Numerical computation by strictly positive finite and circular proofs}}

\newcommand{\Ev}{\operatorname{Ev}}

\newcommand{\ID}{\mathsf{ID}}
\newcommand{\QT}{\mathsf{QT}}

\newcommand{\LJ}{\mathsf{LJ}}
\newcommand{\muL}{\mu\LJ}
\newcommand{\CL}{\mathsf C\mu\LJ}
\newcommand{\fn}[1]{\mathcal F(#1)}
\newcommand{\natt}{\mathsf N}
\newcommand{\one}{\mathbf{1}}
\newcommand{\appl}{\operatorname{app}}

\newcommand{\Hd}{\operatorname{hd}}
\newcommand{\clos}[2]{[#1\,|\,#2]}

\newcommand{\level}{\operatorname{lev}}
\newcommand{\lv}{\lambda_{\rm obs}}

\newcommand{\reduc}{\rightsquigarrow}
\newcommand{\eqh}{\simeq_{\rm h}}

\newcommand{\qte}[1]{\langle #1\rangle_{\rm cut}}

\newcommand{\cS}{\mathsf{CS}}
\newcommand{\cP}{\mathsf{CP}}
\begin{document}
\title{Numerical computation by strictly positive\\[3pt]finite and circular proofs}
\maketitle
\markboth{\running}{\running}
\begin{summarytext}
Which numerical functions can a proof compute by cut reduction when all its recursive types are strictly positive? Finite and circular proofs give exactly the provably recursive functions of $\CA1$. This gives a strict decrease from the class obtained with general positive types. We assign a computable level to each circular proof by examining the domains of recurrent arrows and the greatest fixed points that can recur within a least fixed point. At level at most $n$ we obtain exactly the provably recursive functions of $\ID_n$. A stream of subtrees already realizes the first nonzero level without any arrow in a recursive type body. We also establish the corresponding bounds on numerical consequences of circular arithmetic.
\end{summarytext}

\begingroup\leftskip=1em\rightskip=1em\medskip
\noindent\textit{2020 Mathematics Subject Classification.} Primary 03F03. Secondary 03F35, 03F50.
\par\smallskip\noindent\textit{Keywords.} Circular proofs, cut reduction, strict positivity, recursive types, provably recursive functions.\par\endgroup

\begingroup
\hypersetup{linkcolor=black}
\tableofcontents
\endgroup
\section{Introduction}\label{o:intro}
A tree with countably many immediate subtrees can be described in two ways. A node may supply a function taking a natural number to a subtree. Alternatively it may supply a stream of subtrees. In the first description the branching appears under a function type. In the second it arises from a greatest fixed point inside a least one. Both descriptions give the same numerical lower bound. An upper bound has to explain why further alternations of fixed points cannot by themselves simulate arbitrary higher-type branching.

Curzi and Das \cite[Section 8]{CD} identify the functions of their positive systems with the provably recursive functions of $\Tb=\CA2$ and ask about strict positivity. They expect a decrease in strength. We study their numerical representation by finite cut reductions, allowing sums, products, both kinds of fixed point and arbitrary cuts.

An occurrence of $X$ in a type is strictly positive if the path to it never enters the domain of an arrow. For example, $(X\to A)\to B$ is positive but fails this test, whereas $A\to X$ passes it when $X$ is absent from $A$. We impose the test separately for every binder, including paths through other binders.

Write $\fn{T}$ for the numerical functions computed by indices whose totality is provable in $T$. We write $\PA$ and $\HA$ for Peano and Heyting arithmetic, respectively. We use $T\twosame T'$ for agreement on numerical $\Pi^0_2$ sentences with primitive recursive matrix. Put $\Ta=\CA1$ and $\Tb=\CA2$.
For $n\ge1$ let $\ID_n$ be classical arithmetic with $n$ successive stages of positive arithmetical induction. The operators of a stage use the predicates completed at earlier stages, and full induction and leastness tests use the resulting language. Put $\ID_0=\PA$ and $\ID_{<\omega}=\bigcup_n\ID_n$. We use the equality of the arithmetical consequences of $\ID_{<\omega}$ and $\Ta$, as recalled in \cite[Theorem 6.1]{DM}.
\begin{main}[Strict positivity]\label{o:mainA}
The functions represented by finite strictly positive $\muL$ proofs and by strictly positive circular $\CL$ proofs coincide. Here and in the two finite-level statements we compare total numerical functions. Both classes equal
\[
           \fn{\ID_{<\omega}}=\fn{\Ta},\qquad \Ta=\CA1 .
\]
This gives a proper subclass of $\fn{\Tb}$. Finite strictly positive proofs using $\mu$ alone suffice for the lower bound.
\end{main}

The result concerns the types permitted \emph{throughout} a proof, including cuts and invariants. Strict positivity of its numerical end sequent would impose no restriction at all.

\begin{main}[Finite levels]\label{o:mainB}
There is a computable number $\lv$ of a strictly positive circular proof, defined in Section~\ref{o:levels} from its types. For each $n\geq0$ the functions represented at $\lv\leq n$ are exactly $\fn{\ID_n}$. Each inclusion in the resulting hierarchy is proper. At each level the lower bound uses just finite programs with the corresponding bound on their circular expansions.
\end{main}

Two restrictions on arrows will be useful. For example, with $S(B)=\nu Y.(B\times Y)$ the type $S(\natt\to\natt)$ has a return to $Y$ through a product alone. It meets the restriction on the path back to the binder. It fails the literal ban on every arrow in the body. The stream $S(\natt)$ meets both restrictions. The difference matters when a recursor needs a stream of intermediate functions.
\begin{main}[Recursion without arrows]\label{o:mainC}
Require that the path to each occurrence of its bound variable inside a fixed point body meet no arrow, on either side. Closed function types independent of the live variable may be used. With only least fixed points the functions are exactly $\fn{\PA}$. With least and greatest fixed points they are exactly $\fn{\ID_1}$. These statements hold for both finite and circular proofs.

For circular proofs both equalities remain true under the stronger restriction that \emph{no arrow occurs anywhere in a fixed point body}. For the second lower bound in this stronger form, the only recursive data types needed, besides numbers, come from
\[
                 \mu X.\bigl(\one+\nu Y.(X\times Y)\bigr).
\]
\end{main}

We will also give a first-order consequence in Section~\ref{o:arithmetic}. Our proofs of the upper bounds do not translate a greatest point into the negation of a least point. Such a translation can put a bound variable under two implication domains, destroying the syntactic restriction. Instead we test an output by observing its successive constructors. A failed test includes an instruction for continuing the test, even when a circular proof can defer its next output for an unbounded time.

\topic{Plan of the proof}
Sections~\ref{o:calc} and \ref{o:levels} define the operational problem and the level. The upper bound has two steps. The machine in Section~\ref{o:machine} answers a single request for an output constructor. Sections~\ref{o:internal}--\ref{o:agree} prove that the machine answers the required requests and that its answers are realized by finite cut reductions. Sections~\ref{o:trees} and \ref{o:sep} give the converse constructions and separate the levels. Section~\ref{o:arithmetic} compares computing a function with proving an index total.

\section{The calculi and their computations}\label{o:calc}

We specify the rules to make the representation convention precise. The types are
\[
  A,B::=\one\mid X\mid A+B\mid A\times B\mid A\to B\mid\mu X.A\mid\nu X.A .
\]
An occurrence of the variable bound by a fixed point is \emph{strict} when the path from the body root to it never enters the domain of an arrow. Apply this test at every binder. Terms such as $(A\to B)\to X$ are allowed if $A,B$ are independent of $X$. Types are taken up to renaming of bound variables. Any free type letters in a numerical proof can first be replaced by $\one$. This is a uniform type substitution that preserves the cut computations needed here.

\topic{Rules}
Use the single-succedent calculus of \cite[Figures 2--4 and 10]{CD}. It has general identity, exchange, weakening, contraction, cut, and the ordinary rules for $\one,+,\times,\to$. Two-premise rules split their lists, except that left case analysis uses the same side list in both premises. A list shared in a displayed construction can be obtained by contraction. Write $M=\mu X.F(X)$ and $V=\nu X.F(X)$. Both calculi have right introduction for $M$ by $F(M)$ and left elimination for $V$ by $F(V)$. The finite calculus adds
\[
 \frac{\Gamma,F(C)\vdash C\qquad\Delta,C\vdash B}{\Gamma,\Delta,M\vdash B}
 \qquad
 \frac{\Gamma\vdash C\qquad\Delta,C\vdash F(C)}{\Gamma,\Delta\vdash V}.
\]
In the circular calculus these two rules are replaced by plain left unfolding of $M$ and right folding of $V$. A circular derivation is a finite directed presentation of a proof tree. Taking a premise is one step along a branch.

\topic{Progress}
Follow an occurrence to its corresponding side occurrence or, when principal, to an immediate constituent in the chosen premise, with a folded type followed to its unfolding. At contraction one may follow either copy. In the domain of an implication the side changes. A cut formula has no parent occurrence in the conclusion. Threads may start on a suffix. On each infinite branch there must be a thread principal infinitely often whose outermost recurrent fixed point is a left $\mu$ or a right $\nu$. This is the progress condition of \cite[Definitions 3.6--3.8]{CD}. We justify its finite type presentation below.

\topic{Numerals and reduction}
Let $\natt=\mu X.(\one+X)$. A numeral is a finite proof of $\vdash\natt$ using right folds, injections and unit. Zero folds a left injection and successor a right injection. For a proof of $\natt,\ldots,\natt\vdash\natt$ cut in the input numerals. Representation requires a finite reduction to the output numeral when defined, and no such reduction when undefined \cite[Section 2 and Definition 3.3]{CD}. Reductions on a coderivation are at individual occurrences at finite depth. We use the ordinary structural and commuting cut reductions, the principal rules for the logical connectives, and the cancellation of a fold against an unfold in the circular calculus. A graph presentation shares subderivations, but a reduction can always be made at a single occurrence in the unfolded tree.

\begin{lem}[Passing to circular proofs]\label{o:expand}
A finite strict derivation has a strict circular expansion simulating its cut computations. If all variable returns avoid arrows on both sides, this remains true of the expansion.
\end{lem}
\begin{proof}
Use the (co)iteration expansion of \cite[Example 3.4 and Proposition 3.9]{CD}. In the inductive case first unfold $M$, map the recursive computation over $F$ and use the given algebra. The other premise consumes the result. In the coinductive case use the seed, apply the step and map the continuation over $F$ under a fold. The functor derivations for $F$ traverse a sum or product by cases or projections. At an arrow the domain is independent of the moving variable, so only the consequent changes. Inner binders have the same strictness property. The added types are obtained by inserting closed argument types for parameters in these bodies, with bound variables freshened. Thus no new domain on a path back to a live variable is introduced.

For the second assertion, on a path to a variable of an existing binder, substitution at a different variable cannot insert a new intermediate arrow. Inside a substituted closed type the property is inherited from that type. In the functor construction inner fixed points retain their bodies up to these parameter substitutions. Arrows introduced to implement an application or to abstract an argument surround complete types and cannot be on a path from an existing binder to its own variable. The argument does not require the carrier $C$ of an iteration to be arrow-free.
\end{proof}

\section{Types, priorities and the observation level}\label{o:levels}

For a closed type make a finite graph by taking immediate constituents and unfolding a binder once whenever a new type is reached. Use identical types as a single vertex. At an arrow distinguish the edge to its domain, called a \emph{domain edge}, from the ordinary edge to its codomain. A path using no domain edges is an observation path. The full graph also records dependencies of the tests at arrows.

\begin{lem}[Finite closure]\label{o:syntax}
The graph is finite. No directed cycle uses a domain edge. On an infinite path of constituent and unfolding steps a unique least recurrent binder exists in the subexpression order on closed types. Its kind is unchanged by deleting any finite prefix.
\end{lem}
\begin{proof}
Rename the original binders apart. Traverse the finite syntax tree, at a binder storing its closure with the enclosing variables already replaced by their stored types. Traverse the body with this new binding. A call to a variable points back to its stored type. This gives a finite list containing all closed types visited, with the indicated edges. Even after identifying equal types, any path lifts starting at the original occurrence since the chosen constituent or unfolding is available there with exactly the indicated closed type. A variable jump in this description is part of reaching the referenced type.

In this lift a domain step enters a proper subtree with no return to the binders formerly in scope, by strictness. Thus there are finitely many domain steps. An infinite path has infinitely many unfoldings. Choose a recurrent binder occurrence of least syntax depth. After finitely many steps the path cannot go above that occurrence again. Two incomparable occurrences visited infinitely often would require infinitely many returns to shallower binders. Between consecutive returns to the chosen binder every visited binder that can lead back to it contains its closed type as a subexpression. Indeed, the return is either by an explicit occurrence of the variable or by a call to an intervening binder with the same property. Tracing the captured substitutions gives the containment. For a different inner binder it is proper. This proves the assertion in the closed graph as well.
\end{proof}

Order the binder vertices by increasing size, breaking ties in a fixed way. Equivalently assign integer priorities in any fixed linear extension of proper subexpression. Smaller priorities are more significant. For a finite collection of types use one order on the union of their closures. By Lemma~\ref{o:syntax} this implements the smallest recurrent principal formula convention, independently of tie breaking. One may use the same presentation after an unfolding since the reachable graph at the new type is its own closure.

\begin{dfn}[The level]\label{o:deflevel}
In the graph of ordinary edges, take a least binder $M$ and delete the binder vertices of smaller priority than $M$. Write $C_M$ for the strongly connected component of $M$ in this graph. Ignore $M$ if there is no nonempty return to it. Otherwise let $\mathcal D_M$ consist of the domains of the arrow vertices in $C_M$. Set $c(M)=0$ if $\mathcal D_M=\varnothing$ and no infinite path within $C_M$ has dominant $\nu$. In every other case put
\[
 c(M)=1+\max\bigl(\{0\}\cup\{\level(D):D\in\mathcal D_M\}\bigr).
\]
Here and below a least binder means a binder of kind $\mu$. Define $\level(A)$ as the maximum of zero and the $c(M)$ in the full closure of $A$, including all domain dependencies. The level $\lv$ of a circular proof is the maximum over its types.
\end{dfn}

Every recursive use of $\level$ on the right crosses a domain edge, so this is a finite calculation. The test about infinite paths is finite as well. For each greatest binder in $C_M$ delete vertices of higher significance and test for a return to that binder. The restriction to $C_M$ before this second deletion is essential. Priority ties need not be standardized across proofs if one uses a fixed ordering by size and a syntactic tie break throughout.

\begin{exm}\label{o:examples}
$\level(\natt)=0$. Products, sums and arrows joining closed types have the maximum of their levels. Arbitrary simple types over numbers have level zero. Define
\[
   \Omega_0=\natt,\qquad
   \Omega_{j+1}=\mu X.\bigl(\one+(\Omega_j\to X)\bigr).
\]
Here $\level(\Omega_j)=j$, since the recurrent arrow of the new binder tests exactly $\Omega_j$. For $W=\mu X.(\one+\nu Y.(X\times Y))$ there is no domain test. The component of the outer binder admits the path that always goes from a stream to its tail. This path has dominant $\nu$, so $\level(W)=1$. By contrast, in $\nu Y.\mu X.(Y+X)$ the outer $\nu$ is deleted before computing the cost of the inner $\mu$, giving level zero. The order of the binders matters.
\end{exm}
\begin{exm}[Domain tests and tail observations]\label{o:levelpair}
The two paths in Figure~\ref{fig:oscc} describe the new recurrent component of each type. Components inside the completed domain have already been counted.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,vertex/.style={draw=accent,fill=accent!4,rounded corners=2pt,minimum height=7mm,minimum width=12mm},every node/.style={font=\small,text=ink}]
\node[vertex] (m) at (0,0) {$\mu X$};
\node[vertex] (a) at (2.4,0) {$\to$};
\node[vertex] (d) at (4.8,0) {$\Omega_j$};
\draw[->] (m) -- node[above] {node} (a);
\draw[->,dashed,accent] (a)--node[above]{domain} (d);
\draw[->] (a) to[bend left=46] node[below]{result} (m);
\node[vertex] (n) at (8,0) {$\mu X$};
\node[vertex] (s) at (10.5,0) {$\nu Y$};
\draw[->] (n)--node[above]{node} (s);
\draw[->] (s) to[bend left=46] node[below]{head} (n);
\draw[->,accent] (s) to[out=30,in=-30,looseness=5] node[right]{tail} (s);
\node at (2.4,-1.55) {$\level(\Omega_{j+1})=1+\level(\Omega_j)$};
\node at (9.5,-1.55) {$\level(W)=1$};
\end{tikzpicture}
\caption{Observation paths for a tree with a function at a node and for a tree with a stream at a node. Sums, projections and terminal choices are contracted. The dashed edge invokes an independent test.}\label{fig:oscc}
\end{figure}

For $\Omega_1$ the only domain is $\natt$, whose successor loop has no arrow and no recurrent greatest binder. Thus $c(\Omega_1)=1+0$. At $\Omega_2$ an observation can supply an entire first-level tree. The domain edge contributes $1+\level(\Omega_1)=2$. For $W$ the tail loop alone supplies a dominant greatest binder in $C_W$, giving cost one without an arrow. Replacing each leaf by a completed coefficient of level two can raise the maximum over the closure while leaving this tail calculation unchanged.
\end{exm}

There are two reasons for the positive cost in Definition~\ref{o:deflevel}. A recurrent arrow can be tested at any one of infinitely many argument codes. Even with finite branching there can be an obligation to return infinitely often to a specified priority. Searching only for arbitrarily long paths fails for the second obligation. For instance, for each $m$ a path can wait $m$ steps before it commits to making exactly $m$ returns.

\section{A machine for single observations}\label{o:machine}

Fix a regular proof graph. A closure $\clos{P}{\vec a}$ consists of a vertex and an ordered environment of codes, one for each input occurrence. Codes are numbers and may contain finite lists of earlier codes. We also allow an application code $\appl(e,a)$, data constructors and ordinary indices for partial recursive head computations. Codes are constructed without forcing their contents. All coding operations are primitive recursive. The function $\Hd(e)$ is a partial recursive function with tagged records as values. It can be specified by a stack interpreter for the following equations. No decision about validity of a code occurs in that interpreter.

The possible records are the unit tag, a pair of codes, an injection tag with one code, a function index returning a code on an input code, and a fold tag with one code. Write $e\eqh f$ if their head computations both diverge or yield identical records. An application forces the function head, obtains its returned code at the specified argument and forwards the head of that code. A missing tag, a mismatched tag or a nonterminating computation can be treated as failure at the current observation. In the definition of the machine an unexpected tag is sent to divergence. In particular $e\eqh f$ implies $\appl(e,a)\eqh\appl(f,a)$.

\begin{center}
\begin{tabular}{@{}p{0.22\linewidth}p{0.71\linewidth}@{}}
\toprule
Last inference & Action of the machine on a demand for a head\\
\midrule
Identity, structural & Forward the selected code or the premise closure with reordered, duplicated or deleted inputs.\\
Right unit, product, sum & Return the unit record, the pair of premise closures, or the chosen injection with its premise closure.\\
Right implication & Return the index mapping $a$ to the body closure with the additional input $a$.\\
Right fixed point & Return a fold containing the premise closure.\\
Left unit, product, sum & Inspect the designated input. Forward the premise with no new code, the two children, or the selected child on the selected side.\\
Left fixed point & Inspect a fold and pass its contents to the premise.\\
Left implication & Force the function input $e$ to an index $g$. Obtain the code $g(u)$ on the first premise closure $u$ and pass it to the second premise. Forward that premise.\\
Cut & Supply the first closure to the second premise in the cut position and forward the second closure.\\
\bottomrule
\end{tabular}
\end{center}
At a left arrow we obtain the application code before forwarding, without demanding the head of that result. For a proof-generated function this only extends the stored environment of its body. With arbitrary codes, validity of $\appl(e,u)$ implies termination of the index call $g(u)$ because the application has a matching head. Its returned code has the same partial head as the application. Only the appropriate sublist of an environment is used at a split. The machine is deterministic. A finite computation is an ordinary finite tree of demands and returns, even if a vertex is reached many times. In a finite environment this does not put an upper bound on the depths of computations that actually terminate.

\subsection{Good observations}

At a state $(A,e)$ demand a matching head. Divergence or a wrong tag is a finite fault. At unit a matching record finishes successfully. At a product one may choose either component. At a sum follow the recorded injection. At a fold follow the contained code to the unfolded type. At $D\to B$ one may choose any valid code $a$ for $D$ and continue at $(B,\appl(e,a))$. A valid function tag must be present even when no such argument exists. Checking an argument is a separate test. The current observation continues at the codomain.

A bad observation is a finite path ending in a fault or an infinite path whose dominant binder is $\mu$. Call $e$ valid at $A$ when there is no bad observation. This is a well-defined external definition by recursion across domain edges. There is no recursion of this kind within an observation. At $\natt$ validity requires a finite sequence of folds and right injections followed by a fold, a left injection and unit. Infinite successor data would give an infinite bad path.

We also use a binary version, only for comparing results of computations. Demand matching tags on both sides, including agreement of the chosen summand. At a function choose a pair of related arguments of the domain. At all other steps follow the same component on both sides. A mismatch or divergence of either head is a fault. Write $e\simeq_A f$ for absence of a bad paired observation. Neither interpretation asks for equality of function indices. In both tests a replacement by a code with the same partial head preserves the available continuations, including applications in the sense of $\eqh$.

\begin{lem}\label{o:per}
The binary test is a partial equivalence relation. At a function type it is exactly the requirement of two function heads and related outputs on all related inputs. At $\natt$ it is agreement on the same finite numeral.
\end{lem}
\begin{proof}
Symmetry follows by reversing the two observations, using symmetry on domains. For transitivity suppose $a\simeq_A b$ and $b\simeq_A c$. A bad observation of $(a,c)$ can be followed with $b$ in the middle. At an arrow with challenge $(u,w)$ use $(u,u)$ on the first pair and $(u,w)$ on the second. The first challenge is allowed by symmetry and transitivity already established on the domain. A finite fault contradicts agreement of the two consecutive pairs. An infinite bad observation would have the same dominant binder in both pairs, since matching heads force the same types. This proves the assertion by induction on domain dependencies. The local clauses follow by prefixing or removing one observation and using Lemma~\ref{o:syntax}.
\end{proof}

\section{Defining valid programs at the stated level}\label{o:internal}

We now work in first-order arithmetic with finitely iterated inductive definitions. An infinite sequence in an argument internal to this theory will always be a sequence with a specified definable graph, possibly using the inductive predicates and number parameters. Statements about arbitrary such sequences denote a scheme, applied to finitely many formulas for each proof. We do not add a predicate for truth in the theory being used.

\begin{lem}[Witnesses to failure]\label{o:witness}
For a fixed finite collection of types of level at most $n$, there are validity predicates in $\ID_n$ with the one-observation clauses of Section~\ref{o:machine}. At every invalid state the theory can choose a bad observation uniformly by formulas of its language. No valid state has a definable bad observation, with parameters allowed. The assertions hold also for paired observations.
\end{lem}
\begin{proof}
Compute domain predicates before the observations using them. Intermediate predicates for any domain $D$ use at most $\level(D)$ stages. Once the domain predicates are available, all finite paths, head tests, divergence tests and faults are arithmetical relative to those predicates. Only infinite bad paths require discussion.

\topic{A recurrent return}
For a binder $M$ of kind $\mu$ with $c(M)>0$, consider configurations of type $M$. A successor of $u$ is a configuration $v$ reached by a nonempty finite legal observation segment returning to $M$, staying in $C_M$. Intermediate visits to $M$ can be forbidden. Call this relation $R_M(u,v)$. A configuration here includes the code or pair of codes. The type graph is fixed. Checking a segment uses only domain tests in $\mathcal D_M$, including at its end if appropriate. Hence $R_M$ is a formula of the language of $\ID_{c(M)-1}$. Form at the next stage the accessibility predicate
\[
             I_M=\mu Z u.\ \forall v\,(R_M(u,v)\to Z(v)).
\]
From a configuration outside $I_M$ there is a successor outside $I_M$. Choose the least coded segment together with such an endpoint and iterate. This is number recursion relative to the available predicates. More explicitly, define each finite initial list by the least-choice condition at every index and use number induction for existence and uniqueness. Nonempty segments give an infinite observation with infinitely many visits to $M$ and no priority smaller than its priority.

Conversely, no definable sequence of returns can begin in $I_M$. Given a purported sequence $u_i$, use the induction predicate $u\mapsto\forall i\,(u\ne u_i)$. A violation at $i$ contradicts the hypothesis for the successor $u_{i+1}$. This use of leastness is the reason to allow test formulas from the full current language. It applies even to a sequence defined using other inductive predicates at the same or higher stage of the fixed theory.

\topic{No inductive cost}
For a recurrent $M$ with $c(M)=0$, use instead the arithmetical test for arbitrarily long paths inside $C_M$ starting at the configuration of type $M$. The relation between configurations within this component has finitely many successors at each point. Once a head is read, the only possible nondeterminism here is selection of a product component. Divergence supplies no successor. If path lengths are unbounded then a successor has the same unboundedness property, since otherwise the finitely many bounds have a maximum. Iterating least choice gives a definable infinite path, and the second zero-cost hypothesis makes it bad. For this last assertion one can use the least recurrent priority on the finite graph. A dominant $\nu$ on the resulting path would give a finite return of the forbidden kind. Conversely any infinite path staying there gives the unboundedness test. We did not have to decide whether there are infinitely many visits to $M$ on the path obtained in this case.

\topic{Combining the tests}
Declare a configuration invalid if a finite legal prefix ends in a fault, or leads to a positive-cost failure $u\notin I_M$, or leads to one of the zero-cost unboundedness tests. A finite path can pass through several other components beforehand. This outer search is first-order and does not increase the stage count. Among the successful tests choose the least code of a prefix and reason, then use the specified continuation. Any definable infinite bad path is detected. For such a path, after the last smaller priority, take a visit to its recurrent dominant $M$. The following segments between visits are confined to $C_M$. They contradict membership in $I_M$ or give the required unbounded lengths.

All these tests are formulas within the claimed bound. At each stage finitely many independent accessibility definitions can be combined by one tag. A predicate for a domain is built by the same construction at its smaller domain-dependency depth, even when its numerical level is unchanged. The only domain predicates used inside $I_M$ have strictly smaller numerical level. Thus the staging is legitimate.

Prefixing a step to a definable bad observation or taking its tail is definable. The two directions just proved give exactly the one-step clauses and invariance under replacement by a code with the same partial head. For a finite fault with a divergent head this is immediate. For an infinite path, the same choices of arguments and components are legal, and the dominant binder is unchanged. The proof for paired tests uses the same $C_M$ and the same dependency bound.
\end{proof}

\begin{rem}
For one proof, the admissible choice of a bad observation in Lemma~\ref{o:witness} can be stored as its starting configuration, a reason and a position in the chosen observation. The actual choices may use the predicates $I_M$. The program whose totality is proved never queries these predicates.
\end{rem}

\subsection{Using the external progress hypothesis}

\begin{lem}\label{o:ram}
For a fixed finite progressing proof graph a definable infinite branch has a definable progressing thread, provably in $\ID_n$ for every $n\geq0$. The graph need not be parameterized by a proof code in this assertion.
\end{lem}
\begin{proof}
Use a finite word automaton for the existence of a successful occurrence thread. It may wait for a suffix, then records an occurrence and follows its ancestry. Record the priority and side at a principal unfolding, with acceptance for a left $\mu$ or right $\nu$. Give passive and waiting steps a larger rejecting priority. A finer order between sides of the same binder makes no difference, since a thread eventually stops changing side. Infinite principal activity requires infinitely many unfoldings, by finiteness of the type trees between unfoldings. If desired, replace the resulting ordered list of outcomes by integers with the required parities.

Summarize a nonempty branch segment by its endpoint proof vertices and the set of all triples consisting of an initial state, a final state and a minimum priority attained along a run on that segment. Composition matches the middle state and takes minimum. These summaries form a finite table, obtained by finite closure from single steps. Each entry has a witnessing segment. For a reachable loop summary, infinite repetition of that segment gives an actual branch after a prefix. By progress there is an accepting run on the repeated segment, starting with the option to wait. Thus in the finite graph of its triples there is a reachable accepting closed walk, possibly after some waiting blocks. This is a finite test on each of finitely many summaries. Its positive results and the closure table have proofs already in arithmetic. This use of a fixed graph avoids internalizing a universal assertion about all infinite branches.

Color pairs of positions of the given branch by the intervening summary. To see the required homogeneous sequence is definable, maintain an infinite reservoir specified by a finite list of constraints on the pair colors with earlier choices. Take its first member and the least color leaving an infinite subreservoir beyond that member. Existence follows by finite partition. For a fixed color formula, infinitude of the current reservoir is again one formula with the finite list as number parameter. Induction constructs the greedy sequence of constraints. Thin to an infinite subsequence on which the selected color is constant, by taking successive occurrences of the least color occurring infinitely often. All the definitions are arithmetical in the given predicates.

Between consecutive selected positions the same loop summary now occurs. Transfer the accepting walk and its finite approach from the table, in each block using the least finite run witnessing its triple. The resulting definable thread progresses. The argument works with every formula defining the initial branch in the expanded language.
\end{proof}

\section{The fundamental argument}\label{o:fund}

\begin{thm}\label{o:fundamental}
For a fixed strict circular proof of level at most $n$, $\ID_n$ proves that every vertex closure is valid on every valid environment. In the paired interpretation the vertex maps componentwise related environments to related outputs.
\end{thm}
\begin{proof}
The same construction works for the two assertions. In paired mode take two copies of the vertex with their two environments. Suppose there is a failure. Maintain along one branch a valid environment and a \emph{chosen bad observation} of the output. In paired mode validity means the paired test throughout. At a forwarding step copy the remaining choices of this observation. This is allowed even when the head diverges, by the partial head equality and Lemma~\ref{o:witness}.

\begin{enumerate}
\item An identity would identify the invalid output with a valid input. Right unit cannot fail. Exchange, contraction and weakening supply the new valid environment and keep the observation.
\item A right constructor supplies a matching head. A fault there is impossible. The next step of the chosen bad observation selects the premise, taking the recorded argument at a right arrow, and leaving a bad tail at that premise. At an arrow the premise and the application on the observation have the same partial head. A right fold similarly consumes one observation.
\item At a left constructor other than implication, the input is valid. Its required head therefore exists and the children passed to the premise are valid. In paired mode the same rule branch is selected, in particular for a sum. The bad output observation is forwarded.
\item At a cut, test the first premise closure with its prescribed inputs. If invalid, go to this premise with a fresh bad observation from Lemma~\ref{o:witness}. If valid, supply it as a new input to the second premise and forward the old bad observation.
\item At a left arrow test the argument premise in the same way. On failure go to it with a fresh observation. On success apply the valid function input to the valid argument and pass the result to the second premise, still with the old output observation. This use of the function clause certifies a legal argument for the input thread.
\end{enumerate}

At every step the construction can continue. A bad observation need not be chosen anew each time its starting code has an equal partial head. Store its original choices and the number already consumed, adjusting the current code by the corresponding forwarding operation. No test of equality of extensional functions is needed. The cases above are definable choices on numerical data, with the fixed predicates from Lemma~\ref{o:witness}. Full number induction constructs a definable infinite branch. Lemma~\ref{o:ram} gives a progressing thread on it. Discard its finite initial part through the last side change, using Lemma~\ref{o:syntax}.

If it stays on the left, its principal steps read one valid input along a legal observation. Passive steps and a choice between identical copies do not change the code. Each left implication step on this tail enters the consequent on a certified argument. All steps are definable from the branch and thread. Infinitely many unfoldings yield an infinite bad observation, since left progress has dominant $\mu$. This contradicts validity.

If it stays on the right, the succedent is unique. Going to a first premise at a cut breaks its ancestry. Going to the argument of a left implication breaks that ancestry as well. Hence on this tail there are no fresh bad observations. Every active right step consumes one step of the same chosen bad observation, with the same type sequence even across forwarding. Progress requires infinitely many such steps. Thus the observation is infinite and has dominant $\mu$, whereas the right thread requires dominant $\nu$. This is impossible.
\end{proof}

\begin{cor}\label{o:num}
For each numerical proof of level at most $n$ there is a partial recursive evaluator whose totality on all input numerals is provable in $\ID_n$.
\end{cor}
\begin{proof}
Validity of the input numeral codes follows by number induction. Force the output successively at its folds and injections, counting right injections, and check the final unit. A failed demand gives a finite fault. If arbitrarily many successors were read, the deterministic procedure would give a definable infinite observation with dominant least binder $\natt$. Lemma~\ref{o:witness} excludes this. The procedure halts and returns its count.
\end{proof}

\section{Agreement with cut reduction}\label{o:agree}

The numerical complexity bound just proved concerns a machine. Representation is stated using a relation on proofs. We verify both existence and uniqueness of the numeral for the circular proofs. Only the numerical equality part of this verification is needed to bound a function already known to be represented on all inputs.

\begin{lem}[Realizing a head by cuts]\label{o:quote}
For a proof closure with an environment of closed proof closures, a finite head computation can be realized by finitely many cut reductions to the corresponding right rule with its premise closures. At an arrow the premise retains its single open argument.
\end{lem}
\begin{proof}
Write $\qte{\clos{P}{a_1,\ldots,a_k}}$ for the proof obtained by cutting the closed proofs $\qte{a_i}$ into the indicated inputs of $P$. Use actual finite numeral proofs for the original inputs. In a computation starting there, the function heads are always right implications with environments. Their indices return body closures with one more argument. Thus every code to be quoted is a finite environment expression over proof vertices. Quoting does not expand all the cycles in a vertex.

Here are the commuting operations used in this argument. Regard the input occurrences as labelled, reinstating exchanges when an inference needs its principal input last. A cut with a closed proof on a passive occurrence commutes into the premise inheriting it, into both premises if the occurrence is shared. At a cut in the receiving proof this is cut--cut permutation into the premise using that input. Two cuts on independent input positions can be put in either nesting order by the same permutation. At weakening a cut on the weakened occurrence disappears, and at contraction it is copied into the two input positions. The usual contractions on the context of the copied proof are empty here. These are precisely structural or nonprincipal LJ permutations. In particular transporting a finite list of closed substitutions through one rule takes finitely many steps and does not require the premises to be normalized.

Induct on the finite tree of the head computation. Transport the passive substitutions as just described. A right rule gives the desired head directly, with closed substitutions underneath it and the fresh argument left open at an arrow. Identity returns the substituted proof. A cut becomes the quotation of the second premise supplied with the quoted first closure. For structural steps apply the corresponding permutation and the induction hypothesis on the forwarded computation.

For a left rule first expose the head of the distinguished closed input, using the induction hypothesis on that subcomputation. A product cut gives two cuts, a sum cut the cut in the indicated branch, and unit removes the argument. A fold cut against the left unfolding becomes a cut on the contents \cite[Figure 11]{CD}. These are the quotations of the environments passed to the respective premises. For a left implication let $U$ be the closed argument proof and $T$ the body at the exposed right implication. The principal step cuts $U$ into the open position of $T$, and cuts this result into the continuation. This is exactly the body closure produced by the head index on the argument closure, whether or not its result will be inspected. Apply induction to the forwarded computation in each case. The induction parameter has been a finite computation, never the height of the regular derivation.
\end{proof}

\begin{lem}[Invariance]\label{o:equal}
On componentwise self-related inputs, an individual circular cut reduction preserves the $\simeq_A$-class of the output. This holds under finite proof contexts and for every finite sequence of reductions.
\end{lem}
\begin{proof}
A rooted subproof of a reachable vertex is progressing, since any of its infinite branches can be prefixed by a path to the vertex. For each type take the quotient of its self-related codes by the binary relation of Lemma~\ref{o:per}. By Theorem~\ref{o:fundamental} every subproof gives an extensional map on the product of the input quotients. The interpretation of the basic proof operations follows directly from their head clauses.
\begin{itemize}
\item Substitution at a cut is composition in the indicated input. Structural maps permute, project or duplicate inputs. Pairing, injections and case analysis use their indicated components on related representatives.
\item Every arrow class acts on argument classes by application. Two such classes agree if they have the same action, by the function clause of Lemma~\ref{o:per}. This asserts injectivity into a space of maps and needs no claim that every set function has a code. A right implication applied to an argument is the map of its body at the enlarged input.
\item Folding and reading a fold are inverse on classes by the one-step clauses. In particular infinite coinductive data require no finite normal form for this assertion.
\end{itemize}
These equations prove invariance for the principal reductions. For the commuting ones, substituting a map into a passive argument before or after a rule gives the same value at each tuple. At case analysis fix the input summand and compare the selected premise. If the cut is on the other side of case analysis, postcompose on the selected branch. At right implication compare after an arbitrary additional argument. At a left implication the body uses the value of the argument map followed by application and substitution. Commuting a cut into either premise therefore uses associativity of substitution. At contraction the two copies have the same value and at weakening the substituted argument is ignored. The cut--cut case is ordinary composition with a tuple of arguments. This covers the structural permutations in either order. The equalities are on total maps on the stated domains, so the possible change in order of demands in a conversion poses no issue.

A reduction at positive depth changes one finite context above the redex. The resulting tree is still regular and progressing, since only a finite arrangement of rules above unchanged subproofs has been replaced. Apply congruence of the displayed operations up that finite context. Induction on the number of reductions proves the assertion. This argument needs no confluence theorem for arbitrary coderivations.
\end{proof}

\begin{prop}[Numerical adequacy]\label{o:upper}
Every numerical strict circular proof of level at most $n$ reduces on each numeral tuple to a unique numeral. The induced function belongs to $\fn{\ID_n}$.
\end{prop}
\begin{proof}
Apply Lemma~\ref{o:quote} to the finite demands in Corollary~\ref{o:num}, reducing inside each successive right rule. This gives a reduction to the numeral returned by the machine. Lemma~\ref{o:equal} and the separation of distinct numerals in Lemma~\ref{o:per} exclude any other numeral. For the upper bound we need only the internal proof of totality of the machine. The comparison of its numerical outputs with proof reductions can be made in the external metatheory.
\end{proof}

For a total function represented in the finite calculus, Lemma~\ref{o:expand} carries its reductions to a circular proof, and Proposition~\ref{o:upper} bounds the resulting function. For circular proofs the argument proves directly that the partial-function convention does not add partial functions. For finite proofs the general total-function result of \cite{CD} also applies to the subclass. We will give explicit finite reductions for the lower bounds.

\section{Lower bounds from iterated trees}\label{o:trees}

We recall exactly which witness extraction is used. Numerical totality of a machine $e$ is the sentence
\[
           \operatorname{Tot}(e)=\forall x\,\exists s\,H(e,x,s)
\]
for a primitive recursive halting computation predicate. The output is primitive recursive in a successful computation code. For $\PA$ use the standard witness theorem for Gödel's system $T$. For $\ID_n$ with $n>0$ use Avigad and Towsner \cite[Theorem 2.6, Theorem 6.1 and the paragraph following it]{AT}. They obtain a witnessing term of $T_{\Omega_n}$ for a provable numerical universal-existential sentence. Their Section 6 gives the changes to the one-tree argument for finite iteration. We use this iterated assertion as stated there. Applying the output projection to the witnessing term gives a numerical term for the function itself.

The types of $T_{\Omega_n}$ are generated by numbers, products, function spaces and the successive tree sorts up to $\Omega_n$. The tree operations are a leaf, formation of a supremum from a family indexed by the preceding sort, selection of that family, and primitive recursion with arbitrary result type. Numbers are treated by ordinary primitive recursion. We use the notation of Example~\ref{o:examples} for the proof types as well as the corresponding mathematical sorts.

\begin{lem}\label{o:treecompile}
Every numerical function of $T_{\Omega_n}$ is represented by a finite strict $\mu$ proof whose circular expansion has level at most $n$.
\end{lem}
\begin{proof}
Variables and substitution are identity and cut. Implement abstraction by a right arrow and application by cutting against a left arrow with identity continuation. Pairing and projection use the two product rules. For numbers, folding after a left or right injection gives the two constructors. The finite left iterator gives iteration at any result type. To retain the predecessor as well, iterate with a pair of the number and the result, rebuilding the number in the first component. These implement the equations of primitive recursion by the principal cut reductions.

At $\Omega_{j+1}$ put $D=\Omega_j$. Write $e$ for a leaf and $\sup f$ for the node with family $f$. Both are introduced by a right fold. To obtain the family of a node, first construct a one-step destructor by iteration with carrier $\one+(D\to\Omega_{j+1})$, rebuilding the fold of each child in the step. At a leaf choose the specified default family, for example the constant leaf. At a node this recovers its family up to its observations. We need the following recursion equations for initial result $z$ and step $g$.
\[
 U(e)=z,\qquad
 U(\sup f)=g\bigl(\lambda i.\,U(f(i))\bigr).
\]
Use the finite iterator with carrier the result type $B$. The algebra acts by the two displayed cases on $\one+(D\to B)$. In the principal tree cut the functor on the right summand sends $f$ to the function that takes $i$ to the recursive computation on $f(i)$, by the two implication rules. If the original subtree family is also required, use the carrier $\Omega_{j+1}\times B$. From a family of such pairs rebuild the tree from the first projections and use the family of second projections for the recursion. This also implements a leaf test.

Here is a verification that the equations suffice under finite cut reduction. Relate a closed proof to a number when it reduces to its numeral, to a pair when it reduces to a pair of related proofs, and to a function when applying it to any proof related to any argument gives a proof related to the corresponding value. For a tree, require reduction to the leaf form at a leaf. At $\sup f$ require reduction to a folded right injection with a family proof whose applications to arguments related to $i$ are related to $f(i)$. This clause is defined by well-founded recursion on the mathematical tree, with the relation at the preceding sort already defined. It does not assume that every mathematical element of a function space has a proof code. Each clause is preserved backwards under finite reduction, since reductions may also take place under applications and constructors.

The principal tree cut and the functor computation just described verify the recursion clause by well-founded induction on the mathematical tree. Indeed, the argument required by $g$ satisfies the function clause by precisely the induction hypotheses on the children. The paired version gives the same argument for the reconstructed family. It verifies the destructor as well. Number induction treats number recursion. Induction on the term, with related substitutions for all free variables, now gives the relation at its result type. At numerical type the result is the required finite reduction.

In the expansion only numbers and the displayed tree types contribute recurrent components. The functor operations for a tree use the fixed domain $D$ and do not change it. The carriers can be arbitrary simple combinations of the completed types but are never inserted into a new recursive arrow domain. Specifically the intermediate types of a tree step are formed using sums, products and arrows between completed types, including $D\to B$ and the paired form above. Thus Example~\ref{o:examples} bounds every type of the expansion by $n$.
\end{proof}

Together with Proposition~\ref{o:upper} this gives the equalities in Theorem~\ref{o:mainB}. Every regular proof uses finitely many types and hence has some finite level. A finite $\ID_{<\omega}$ proof likewise uses some $\ID_n$. The arithmetical equivalence of $\ID_{<\omega}$ and $\CA1$, in the form recalled by Das and Melgaard \cite[Theorem 6.1]{DM}, gives the equalities in Theorem~\ref{o:mainA}.

\subsection{Trading function arguments for a stream}\label{o:stream}

The absence of arrows on every return to a variable implies that no recurrent component contains an arrow vertex. A cycle through such a vertex would, in the syntax lift, cross that arrow on a returning path. Thus each cost is at most one, and is zero if all binders are least. The same applies to the expansions of the finite proofs under this restriction by Lemma~\ref{o:expand}. Ordinary system $T$ uses number iteration and has the claimed lower bound at zero.

For the next level put
\[
   S(A)=\nu Y.(A\times Y), \qquad W=\mu X.(\one+S(X)).
\]
A stream is observed by unfolding and projecting. Let $\operatorname{nth}(s,i)$ take the head after $i$ tails. For $f:\natt\to A$ define $\operatorname{tab}(f)$ by coiteration from $0$, with step $i\mapsto(f(i),i+1)$. The principal coiteration cut followed by product projection gives, in finitely many steps at each numeral $i$,
\[
             \operatorname{nth}(\operatorname{tab}(f),\overline i)
                  \ \reduc^*\ f(\overline i).
\]
The seed can instead be carried as an extra number argument in a circular presentation, with a right fold at every produced cell.

\begin{prop}[Two tree recursors]\label{o:streamproof}
Every numerical function of $T_{\Omega_1}$ is represented
\begin{enumerate}[label=\textup{(\roman*)}]
 \item by a finite proof in which all variable returns avoid arrows on both sides, and
 \item by a circular proof in which no arrow occurs in any fixed point body.
\end{enumerate}
\end{prop}
\begin{proof}
Represent a mathematical node by a folded right injection of a stream of representations of its children in numerical order. For each index demand just the finite head and tail reductions needed to expose that cell, and apply the tree relation of Lemma~\ref{o:treecompile} to the resulting head. The leaf is unchanged. The tabulation and selection operations above implement the two conversions on every observation. Only $S(W)$ is needed here.

For (i), given a result type $B$, use the finite $W$-iterator with algebra on $\one+S(B)$ given by
\[
               *\longmapsto z,\qquad
               s\longmapsto g(\lambda i.\operatorname{nth}(s,i)).
\]
The functor for $S$ maps a computation over the stream. More explicitly, on a source stream its coiteration step applies the computation to the head and uses the tail as next seed. A principal observation cut therefore gives the mapped head and the continuation on the tail. Number induction gives the mapped cell at every index. A principal $W$ cut now supplies exactly the recursive calls on the children to $g$. Use the paired variant for access to the unprocessed family. The proof of the tree relation goes through by well-founded induction as before. In $S(B)$ the type $B$ can contain arrows, but these do not occur on the path to the variable $Y$ bound by the stream. All occurrences bound by $W$ also avoid arrows. This proves (i).

For (ii) we remove the intermediate $S(B)$, which could contain an arrow in its body. Use the following two mutually recursive proof vertices, suppressing the fixed environment $z,g$.
\begin{align*}
 R &: W\vdash B, & R(e)&=z,& R(\operatorname{node}(s))&=g(\lambda i.\,D(s,i)),\\
 D &: S(W),\natt\vdash B,& D(s,0)&=R(\operatorname{head}(s)),&
 D(s,i+1)&=D(\operatorname{tail}(s),i).
\end{align*}
The equations specify ordinary proof rules. For $R$ unfold left and take cases. In the node case use left implication on $g$ with the argument premise given by right implication and the call to $D$, and identity for the result. For $D$ unfold the number and take cases. In each branch unfold the stream on the left, split the product, weaken the unused component and pass the retained occurrence directly to the displayed call. No cut is inserted between the stream head occurrence and the returning tree input. Use contraction to retain the fixed parameters. The paired recursor is obtained by taking $B$ itself to be a pair. The step reconstructs a node by tabulating a family of first projections of type $W$. This tabulation produces $S(W)$, never a stream of pairs involving the arbitrary result type.

An infinite branch eventually staying in $D$ follows the predecessor of the number indefinitely. If it visits $R$ infinitely often, the left $W$ occurrence continues through the node's stream, through the finitely many tail calls between visits and then through the selected head back to $W$. Its outermost recurrent binder is the left $\mu$ of $W$. The argument premise at $g$ preserves this side input. If a branch enters a closed auxiliary construction and never returns, it has that construction's own progress, in particular the right stream for tabulation. Consequently the graph is progressing. On the numeral $i$ the search $D$ makes just $i$ tail moves before the head call. The same tree induction as for (i) proves correctness on each numerical computation. The only required fixed point bodies are those for numbers, $W$ and streams of $W$. No arrow occurs in them.
\end{proof}

This proves Theorem~\ref{o:mainC}. It is important to distinguish its two formulations. The finite proof given here does not establish a lower bound of $\fn{\ID_1}$ for the finite calculus under the stronger literal ban on all arrows in all fixed point bodies.

\subsection{Finite proofs with a literal ban on arrows in bodies}\label{o:fast}

For the more restrictive finite calculus there is nevertheless a substantial lower bound. Let $\mathcal F$ consist of the numerical functions of finite proofs in which no arrow occurs anywhere in any fixed point body. Free-standing function spaces are still allowed. Let $\mathcal R$ denote $\PA$ with the slow uniform $\Sigma^0_1$ reflection principle for $\PA$ in the convention of Freund \cite[Section 3]{Fre}. We use the ordinary fast-growing hierarchy of that paper, not the slow variant.

\begin{thm}\label{o:eps}
The class $\mathcal F$ contains $F_{\varepsilon_0}$ and contains a function strictly eventually dominating each unary function of $\fn{\mathcal R}$. In particular
\[
           \fn{\PA}\ \subsetneq\ \mathcal F\ \subseteq\ \fn{\ID_1}.
\]
For the lower bound one needs only numbers, products, sums, streams of arrow-free types and the fixed tree type $W$ above.
\end{thm}

\begin{proof}
A numerical function can be stored in a stream of numbers. The crucial point is to tabulate the \emph{result of each recursive call} before using it as a carrier underneath a stream. We detail the resulting constructions.

\topic{A recursion with three constructors}
Temporarily use zero, successor and limit constructors $o$, $s(b)$ and $l(p)$, where $p$ is a stream of smaller trees. They can be used directly at the type $\mu X.(\one+X+S(X))$. The following recoding shows how to dispense with the additional recursive type. In $W$ use a leaf $e$ for zero. Represent a successor by a node with stream $e,b,e,e,\ldots$, and a limit by a node whose head is the fixed nonleaf $\operatorname{node}(e,e,\ldots)$ and whose tail is $p$. At an iteration with arrow-free carrier $B$, return a pair consisting of the leaf bit and the answer of type $B$. The bit is computed by the constructor. In the node step inspect the bit of the first child's pair. For a successor take the second child's answer, and for a limit map projection of the answer over the tail. The auxiliary nonleaf is itself a valid representation of $s(o)$, so there is no undefined branch. Each of these operations is a finite proof of the required equations by the observation calculation for streams. This gives iteration with any arrow-free carrier and arbitrary fixed parameters. All intermediate stream types have arrow-free bodies.

\topic{Trees for the fundamental sequences}
Write $p[n]$ for $\operatorname{nth}(p,n)$ and $\langle b_n\rangle_n$ for tabulation. Use finite iteration on the second argument to put
\[
 \begin{aligned}
   a\oplus o&=a,& a\oplus s(b)&=s(a\oplus b),&
   a\oplus l(p)&=l(\langle a\oplus p[n]\rangle_n).
 \end{aligned}
\]
The rightmost equation uses the stream of recursive results directly. Write $a\odot m$ for the sum of $m$ copies of $a$, by number recursion starting at $o$. By a second tree iteration, again with tree carrier, define
\[
  E(o)=s(o),\qquad
  E(s(b))=l(\langle E(b)\odot(n+1)\rangle_n),\qquad
  E(l(p))=l(\langle E(p[n])\rangle_n).
\]
Put $t_0=s(o)$ and $t_{m+1}=E(t_m)$ by number iteration, and set
\[
                          e_* = l(\langle t_{n+1}\rangle_n).
\]

These are trees of the fundamental sequences for exponentiation to base $\omega$ and the diagonal sequence at $\varepsilon_0$. Here are details about the convention. To a Cantor normal form associate the tree of its successive predecessors and limit approximations. A limit with final summand $\omega^{\delta+1}$ replaces that summand at $n$ by $\omega^\delta\cdot(n+1)$. For final summand $\omega^\lambda$ with $\lambda$ limit use $\omega^{\lambda[n]}$ instead. For $\varepsilon_0$ use $\omega_{n+1}$ with $\omega_0=1$, $\omega_{m+1}=\omega^{\omega_m}$. These are the choices of \cite[Section 2]{Fre}. If a nonzero ordinal $b$ can be appended to $a$ in nonincreasing exponent order, its predecessor or approximation changes only the appended part, allowing that part to become zero. By induction on $b$ the displayed tree sum therefore represents the concatenation. This includes equal exponents, with multiplicities added. It proves correctness of the repeated sum in the successor clause for $E$. Induction on the argument of $E$ now proves the claim about exponentiation, so $e_*$ represents $\varepsilon_0$. There is no need to test well-foundedness of input notations in a proof.

\topic{A stream of values at each tree}
For a numerical stream $r$ write $r^{[m]}(n)$ for $m$ iterations of $x\mapsto r[x]$ starting at $n$. It is computed by number recursion. Use the arrow-free carrier $S(\natt)$ for one final tree iteration.
\[
 \begin{aligned}
    D(o)&=\langle n+1\rangle_n,\\
    D(s(b))&=\langle D(b)^{[n+1]}(n)\rangle_n,\\
    D(l(p))&=\langle D(p[n])[n]\rangle_n .
 \end{aligned}
\]
In the last line the input of the algebra is a stream of numerical streams, so both lookups have arrow-free stream types. On a tree representing $\alpha$, well-founded induction proves $D(\alpha)[n]=F_\alpha(n)$ on each numeral, with finite cut reductions since at a successor the induction hypothesis is used a finite number of times at the intermediate numeral values, and at a limit a single selected child suffices. Hence $D(e_*)[n]$ gives the required function.

Freund \cite[Theorem 3.10]{Fre} proves that every function provably total in $\mathcal R$ is eventually bounded by $F_{\varepsilon_0}$. Consequently $n\mapsto D(e_*)[n]+1$ strictly eventually dominates every such function. It cannot itself belong to $\fn{\mathcal R}$. All functions of $\fn{\PA}$ are already available by number iteration at arbitrary simple types. The upper inclusion is Theorem~\ref{o:mainC} with the weaker restriction on returns.
\end{proof}

The tabulation argument works more generally at results that are finite products of arrow-free types and functions of numerical tuples into such types. Use one numerical stream of results for each function, coding tuples by numbers. Tabulation and lookup form a retraction up to all the observations required in the proof of Lemma~\ref{o:treecompile}. They allow the recursive values to be stored in an arrow-free carrier and decoded for use by the step. This argument gives no enumeration of the total inputs of an arbitrary higher type.

\section{Strictness between the numerical classes}\label{o:sep}

A consistency separation by itself would not separate classes of functions. For instance one can prove termination of a particular constant program using a consistency statement, when the same function has a trivial alternative program. We need a diagonal against every certified index.

\begin{lem}[One more inductive stage]\label{o:ref}
For each fixed $n$, $\ID_{n+1}$ proves uniform soundness of $\ID_n$ proofs for the template $\operatorname{Tot}(e)$.
\end{lem}
\begin{proof}
Here are details of the uniformity in the language of definitions. Use a finite arithmetic signature with a fixed arithmetic definition of the computation test. Use negation normal form for the defining operators, with a distinguished positive predicate letter $P$. Number parameters can be stored in an unchanged coordinate. Predicate names of stage $j$ are given by codes of defining formulas over stages less than $j$. Proof codes include axiom witnesses. This gives a primitive recursive proof check for fixed $n$. The use of normal form for the operators is harmless in the classical theory, by pushing negations to literals and comparing the pre-fixed point tests. Distinct formal names with the same operator can be identified by mutual leastness.

At stage $j\le n$ introduce a single positive definition $W_j(p,t,\eta)$, with $p$ a valid defining code of that stage, $t$ a subformula position in $p$ and $\eta$ a numerical assignment. At arithmetic literals and earlier-stage literals use the indicated test or its negation, with the earlier truth obtained at the defining root of $W_i$, $i<j$. At a call $P(u)$ jump to the defining root for the same $p$ at the updated argument. At the two Boolean connectives take the corresponding Boolean combination, and at quantifiers take the disjunction or conjunction over numerical choices. Reject malformed states. All calls to $W_j$ in this one defining operator are positive. Denote the root value by $V_j(p,x)$. This uses just $n$ inductive stages, and no separate truth definition for the arithmetic coefficients is needed.

At stage $n+1$ obtain satisfaction for all formulas of $\ID_n$, using their negation normal forms and the already fixed $V_j$ at literals of either sign. Again the recursive calls on the syntax are positive. Induction on formula length gives the ordinary satisfaction equations, including substitution and the complement law for negated formulas. In particular these laws apply uniformly to codes of tests from the full stage-$n$ language.

For clarity, fix a variable code $p$ at stage $j$. The equations for $W_j$ and induction on subformula length give evaluation of its defining body at $V_j(p,-)$. For a test with code $q$ and parameters, let $K(x)$ be its satisfaction predicate with these parameters. Suppose evaluation of the defining body at $K$ implies $K$ at each argument. Use the following pre-fixed test for $W_j$. Off the code $p$ take truth. At the root for $p$ take $K$ itself. At every proper subformula use its evaluation with $K$ in place of $P$, by satisfaction after substitution of $q$. Each nonroot row is closed since a recursive literal reads exactly the test at the root. The root row is closed by the assumption on $K$, including when the whole body is a single literal. Leastness gives $V_j(p,-)\subseteq K$. This verifies every coded induction axiom. Testing an earlier inductive definition at a formula of stage $n+1$ is allowed by the stated leastness scheme.

Number induction at the satisfaction formula verifies the general induction scheme. Arithmetic axioms and the logical proof rules follow from compositionality, and number induction on proofs gives soundness. Evaluation of the fixed template $\operatorname{Tot}(e)$ is equivalent to that template itself, uniformly in $e$, by its finite syntax and evaluation of the numeral. The construction also works for $n=0$, with just the last satisfaction definition.
\end{proof}

\begin{prop}\label{o:diagonal}
For every $n\geq0$,
\[
           \fn{\ID_n}\ \subsetneq\ \fn{\ID_{n+1}},
     \qquad
           \fn{\Ta}\ \subsetneq\ \fn{\Tb}.
\]
\end{prop}
\begin{proof}
On input $a=\seq{p,e}$ check whether $p$ proves $\operatorname{Tot}(e)$ in $\ID_n$. If it does, execute machine $e$ at $a$ and add one to its output. Otherwise return zero. Lemma~\ref{o:ref} proves totality of this program in $\ID_{n+1}$. A certified index for the same function would give a contradiction at the pair consisting of its proof and itself.

For the second assertion use the existence of a countable coded $\beta$-model of $\Ta$ in $\Delta^1_2$ comprehension \cite[Section I.13, discussion of Theorem VII.7.6]{Sim}. The stronger $\Tb$ therefore proves existence of a coded $\omega$-model of $\Ta$, which is all we need. For a coded model, the set quantifiers range over numerical codes for the members of its sequence of sets. Arithmetical transfinite recursion through the finite formula depths gives the full satisfaction set. By induction on proofs this gives uniform soundness of $\Ta$ for the same numerical template, using correctness of its primitive recursive computation test in the $\omega$-model. Apply the identical diagonal with $\Ta$ proof codes. The forward inclusions are immediate from the theories.
\end{proof}

With the characterization of the unrestricted positive systems in \cite{CD}, this completes Theorems~\ref{o:mainA}--\ref{o:mainC}. It also gives an actual algorithm, by enumeration and simulation, for a function separating each adjacent pair. It need not be efficient.

\section{First-order circular arithmetic}\label{o:arithmetic}

We next study derivations of first-order formulas. We give a version of the comparison that also specifies the effect of the finite levels. Use intuitionistic first-order arithmetic with number induction for the entire language, and formulas
\[
                       (\sigma Xx.L)(t),\qquad \sigma\in\{\mu,\nu\}.
\]
All predicate variables are bound. Allow additional number parameters, conjunction, disjunction, implication, falsity and both quantifiers. Bound occurrences must be positive in their own bodies, including across nested binders. Number tuples use coding. A strict occurrence crosses no implication domain. An ordinary positive occurrence crosses an even number.

\begin{dfn}
Use single-succedent LJ with cut, the left structural rules, equality replacement, capture-free simultaneous number substitution, and arithmetic axiom leaves. It suffices to take the defining equations, injectivity, the exclusion of zero as a successor, and the number induction scheme. Use one-step unfolding on either side for each kind of fixed point. Require regularity and the occurrence progress condition of Section~\ref{o:calc}, following the immediate subformula at a logical step. Quantifier steps, equality replacement and number substitution retain the formula pattern with new argument values. A back edge identifies equal sequents, with renaming permitted. Write $\cS$ for the strict calculus and $\cP$ for the positive calculus.
\end{dfn}

Compute the level of a strict formula as for types, erasing term arguments, treating a nonrecursive atom as unit, giving each quantifier a continuation edge to its body, and counting a universal quantifier in a component as an arrow with a domain of level zero. An existential has finite branching for observations since its evidence already specifies the witness. Let $\cS_n$ restrict every formula in the graph to level at most $n$. As with types, a recursive call jumps to a stored formula with the binder's captured number parameters and the new argument. Ordinary numerical substitutions change values, not the finite descent and return structure.

\begin{thm}\label{o:arithbounds}
For numerical $\Pi^0_2$ sentences with primitive recursive matrix,
\[
      \cS_n\twosame\ID_n,\qquad
      \cS\twosame\Ta,\qquad
      \cP\twosame\Tb .
\]
The lower bounds for the strict and positive unions already hold with $\mu$ alone.
\end{thm}

\subsection{The strict upper bounds}

\begin{proof}[Proof of the strict upper bounds]
Use the unary observation argument with a number assignment as an extra component of a configuration. An atom requires a unit head and truth of the instantiated atom. Falsity has no valid code. At $\exists x.B$ read a pair of a numerical witness and a code for the body. At $\forall x.B$ observe a function head and choose an arbitrary number as argument. For a fixed point evaluation store the assignment in scope at the binder and on a return update its formal argument. Renaming bound variables apart makes these updates primitive recursive on finite tuples. Conjunction and disjunction use the product and sum clauses.

The support of an implication test is still computed first. At a recurrent universal quantifier the segment test has an unbounded numerical choice but no predicate dependency. Thus Definition~\ref{o:deflevel} with the indicated change gives the proof of Lemma~\ref{o:witness} verbatim at the level of configuration relations. In particular every zero-cost return component has finite internal branching. Formulas agreeing by numerical substitution have the same valid codes at the corresponding assignments, since the finite steps, terminal tests and all returning parameter values agree.

Use the machine of Section~\ref{o:machine} with the following additions. At a right existential supply the term value and the premise closure. At a left existential read the pair and give the eigenvariable its witness value. At a right universal use an index constructing the premise closure under the new number assignment. At a left universal apply the input to the term value and pass the resulting code. Substitution and equality replacement only update the assignment or use equal evaluations. Each of these rules either consumes the chosen bad observation on the right or passes a valid child on the left. If a valid input is falsity the failure assumption is already impossible.

Arithmetic equations have their unit codes. The simple implication axioms such as injectivity use a function returning unit in the true conclusion case, and there is no valid input for a false premise. For number induction use a program that, given the base code $u$ and the step code $g$, returns the function with values
\[
                 h(0)=u,\qquad
                 h(k+1)=\appl(\appl(g,k),h(k)).
\]
This recursion constructs a finite code at every number. Its validity is number induction on the predicate of Lemma~\ref{o:witness}. Curried or paired inputs give the two customary forms of the induction axiom. Universal closures are handled by the assignment clauses.

Lemma~\ref{o:ram} applies to the erased finite templates. The failure-branch proof of Theorem~\ref{o:fundamental} now yields a valid code for any closed conclusion. At $\forall x\exists y\,D(x,y)$ choose the desired input number and read the supplied witness. A primitive recursive test can be written as an equation in a definitional extension. Alternatively, validity at a true-or-false quantifier-free test implies truth by simultaneous induction giving a uniform valid code whenever the test is true. Thus $\ID_n$ proves the sentence. Every fixed strict proof has some finite level.
\end{proof}

\subsection{Explicit induction in a circular calculus}

For the finite comparison take Heyting arithmetic with the closure and leastness principles for $\mu$ and their post-fixed analogues for $\nu$, with tests from the whole language. Write $L(K)$ for substitution of the predicate $K$ into $L$, and $K\inc H$ for pointwise implication.

\begin{lem}[Tree relations at bounded level]\label{p:treelemma}
For $n>0$ the numerical consequences of the intuitionistic finite tree theory $\QT^i_{\Omega_n}$ of \cite{AT} admit an interpretation in finite strictly positive arithmetic. The tree relations and the tests needed to interpret the theory have level at most $n$.
\end{lem}
\begin{proof}
Write $\Ev(e,u,c)$ for the arithmetical assertion that index $e$ on input $u$ returns $c$, and $e\ap u$ for partial application. We give the interpretation from the companion paper \emph{Strict positivity is weaker than positivity in intuitionistic arithmetic with generalised inductive definitions} here to track the level of every test. Equality of programs is extensional on the domain of each input sort.
Use partial equivalence relations on number indices, restricting quantifiers at each type $\tau$ to the self-related elements and interpreting equality by the relation $\sim_\tau$. For $\Omega_0=\NN$ take equality, and for products compare both projections. For a function type take $\Phi_{\sim_\rho,\sim_\tau}$, where
\[
 \Phi_{R,X}(e,f)=\forall u,v\bigl(R(u,v)\to
    \exists c,d\,(\Ev(e,u,c)\land\Ev(f,v,d)\land X(c,d))\bigr).
\]
With $R_j=\sim_{\Omega_j}$ use
\begin{equation}\label{p:treePER}
 R_{j+1}=\mu X(a,b).\bigl((a=b=0)\lor
 \exists e,f\,(a=e+1\land b=f+1\land\Phi_{R_j,X}(e,f))\bigr).
\end{equation}
The previous $R_j$ is fixed, and $X$ is strict. The notation $a=b=0$ abbreviates the conjunction of two equations.

Symmetry follows by induction on the defining relation, exchanging the arguments at the previous sort as well. For transitivity the induction predicate at $(a,b)$ is $\forall t\,(R_{j+1}(b,t)\to R_{j+1}(a,t))$. In the successor case use $R_j(u,u)$ from $R_j(u,w)$ to apply the hypothesis to the values of $e(u),f(u)$. Unfolding the second relation on $b,t$ gives related values of $f(u),g(w)$ where $t=g+1$. Determinism identifies the middle value. The function-type step uses exactly this middle-value argument with transitivity at the codomain. Symmetry and transitivity suffice to infer self-relatedness of both ends of a related pair.

The leaf is coded by $0$, a supremum by $e+1$, and its inverse by subtracting one at a positive code and returning the constant leaf family at zero. These respect the relations. A leaf test is decidable. For the tree induction axiom at a translated formula $A$ use as induction predicate in \eqref{p:treePER}
\[
 R_{j+1}(a,b)\land A(a)\land A(b).
\]
Closure gives the relation, and the hypotheses on each child pair at $(u,u)$ give both induction conclusions, first for $a$ and then for $b$.

For arbitrary result type $\tau$, initial value $z$ and step $g$, use a partial program
\[
 h_{z,g}(0)=z,\qquad
 h_{z,g}(e+1)\simeq g\ap\operatorname{index}(u\mapsto h_{z,g}(e\ap u)).
\]
The inner index is constructed before its body is executed. For related $z,z'$ and $g,g'$ induct on \eqref{p:treePER} to prove termination and relatedness of these two programs on related trees. The induction hypotheses are precisely what makes the two child-family indices related at $\Omega_j\to\tau$. Application of the related steps gives the desired outputs. If the step also takes the original subtrees, conjoin the tree relation to the induction predicate. Number recursion uses number induction. Application and specialization of program indices now give by term induction related, terminating values under related assignments. Formula induction gives invariance under replacement by related elements. This interprets the typed rules and preserves first-order arithmetic.

To check the level, the only implication on a return to the new relation in \eqref{p:treePER} has the completed relation $R_j$ as its domain. Thus the new cost is at most $1+j$, starting from equality at level zero. The product and function clauses connect already closed relations without creating a return to a new binder. Relativizing quantifiers and translating formulas combine these same closed relations. The induction test above conjoins the relation with two instances of such a formula and so also stays within level $n$.
\end{proof}

\begin{lem}\label{o:embed}
The finite positive principles have circular derivations. The construction preserves strictness. In particular for closed tree predicates as in \eqref{p:treePER} it also preserves the maximum of their levels and the levels of the closed test formulas used with them.
\end{lem}
\begin{proof}
Closure and the analogous one-step implications follow from identity and unfolding. For leastness let $P=\mu X.L(X)$ and retain the assumption $L(K)\inc K$. At the sequent with $P(x)$ on the left and $K(x)$ on the right, unfold $P$ and cut on $L(K,x)$. The continuation uses the retained assumption. The other premise maps $L(P,x)$ into $L(K,x)$ by using calls $P(t)\vdash K(t)$ with the same retained assumption. Each such call is a substitution instance of the original sequent. For the greatest principle with $K\inc L(K)$ similarly cut on $L(K,x)$ to map $L(K,x)$ to $L(\nu L,x)$ under the right unfolding.

To construct the maps, traverse the positive and negative positions simultaneously. Use the indicated direction at positive positions and the reversed direction at negative positions. At implication first use the right rule and then left implication, reversing direction in its argument. Use the matching logical rules at products, sums and quantifiers. At an inner fixed point make a vertex comparing the two specializations, unfold them on both sides and continue on the smaller syntax. A call to that inner variable returns to this vertex with the updated numerical arguments. Parameters are left as variables, and substitution steps handle their instances, so the resulting graph is finite. Independent subformulas require only identity.

Infinitely many outer returns carry the left least or right greatest occurrence continuously. If the branch eventually remains in the comparison maps, take the outermost recurrent inner comparison. Follow its left copy for $\mu$ and its right copy for $\nu$. Moving into an implication domain switches the copies' sides, but every return to its own binder has positive polarity and restores the side. The two unfolding rules and the indicated map premises keep this occurrence continuous. Thus every infinite branch progresses. For strict bodies no active parameter moves into an implication domain. For \eqref{p:treePER} a single operator has no nested binder involving its live variable. Substituting a test there puts it only under logical connectives outside its own closed fixed points, creating no higher level. This proves the claimed level assertion.
\end{proof}

\subsection{The numerical lower bounds}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{o:arithbounds}]

For level zero use the $\Pi^0_2$ conservativity of $\PA$ over $\HA$ by the negative translation with a fixed existential conclusion as relative falsity. For $n>0$ first use Avigad and Towsner \cite[Theorem 6.1]{AT} to pass from a numerical $\Pi^0_2$ theorem of $\ID_n$ to the corresponding theorem of $\QT^i_{\Omega_n}$. Then apply the typed interpretation of Lemma~\ref{p:treelemma}. Recall the only recursive equation required for a new tree sort.
\[
 R_{j+1}(a,b)\ \longleftrightarrow\
 (a=b=0)\lor\exists e,f\,(a=e+1\land b=f+1\land\Phi_{R_j,R_{j+1}}(e,f)).
\]
The only new domain check in a returning computation is at $R_j$, besides numerical universal choices. With $R_0$ equality, Definition~\ref{o:deflevel} bounds the level of $R_{j+1}$ by $j+1$. Function and product relations joining closed types add no higher return. In the tree induction rule the test is the relation conjoined with the two specializations of the induction formula. The step calls the test only at its recursive arguments, under no additional binder. This accounts also for the intermediate formulas in translating equality and the recursive term equations.
Lemma~\ref{o:embed} implements all required instances at level at most $n$. Thus the typed theorem gives $\ID_n\subseteq_{\Pi^0_2}\cS_n$. Taking the union gives the lower bound from $\Ta$. Finally \cite[Theorem 7.4 and Proposition 7.5]{CD} give the $\Pi^0_2$ lower bound from $\Tb$ for finite intuitionistic arithmetic with positive least fixed points. Apply Lemma~\ref{o:embed} without the strictness restriction.
\end{proof}

\subsection{Arbitrary positive occurrences}

\begin{proof}[Proof of the remaining upper bound]
We work in $\Tb$ for one finite $\cP$ proof. The change from a strict body is significant. The domain of an implication can now refer back to an active binder, so validity of a domain need not be an earlier predicate. We use a game for each signed formula with a numerical assignment. Sign $+$ asserts truth and sign $-$ asserts falsity. A designated player seeks to verify the signed assertion. At positive conjunction and universal quantification the opponent chooses, and at positive disjunction and existential quantification the designated player chooses. At positive implication the designated player chooses between the negative antecedent and the positive consequent. Under a negative sign reverse player roles and child signs. Atomic play ends according to the signed arithmetic test. Unfolding is forced. The designated player wins an infinite play precisely at dominant $+\nu$ or $-\mu$. Positivity of each returning variable fixes the sign at successive returns to the dominant binder. Changing the starting sign reverses the objective and interchanges players.

The game is arithmetical on a countable graph with a fixed finite priority bound, using the same closed patterns as before, now allowing domain returns. Finiteness of the closure and uniqueness of the dominant binder in Lemma~\ref{o:syntax} use only syntax and capture, even when domain steps recur. It is the exclusion of recurrent side changes that previously used strictness. Use absorbing terminal loops and assign priorities at unfoldings in order of significance, with parity specifying the winning sign and kind. Other steps get a larger priority. Reverse a largest-priority convention by subtraction from a fixed sufficiently large even integer if necessary.

By Kołodziejczyk and Michalewski \cite[Lemma 4.6]{KM}, $\Tb$ proves positional determinacy at each fixed finite priority bound. Exactly one sign admits a winning strategy for the designated player. To get all the required strategies simultaneously, add a start where the opponent chooses a formula template and its assignment and the designated player then chooses a sign. Include the finitely many templates used in axioms. The opponent cannot win because its initial choice already has a winning sign. Determinacy of the combined game supplies one strategy for all the choices, without an appeal to countable choice. Its sign answers give the truth sets. The local connectives obey classical truth conditions by the rules of the game and determinacy. Unfolding, substitution and replacement by equal argument values preserve them. At a number induction leaf use induction on the corresponding truth set.

Suppose a sequent fails for an assignment. Store a winning play history for each left occurrence with sign $+$ and the right occurrence with sign $-$. More precisely store a finite history consistent with the relevant winning strategy, so that its continuation still wins. At a choice of the designated player follow that strategy to choose a premise or eigenvariable value. At a choice of the opponent retain the appropriate continuation for each required child. For example, a true left implication chooses either a false antecedent, giving the first premise, or a true consequent, giving the second. A false right implication supplies both the true antecedent and the false consequent. Instantiations by terms use their numerical values. Copy the full history at contraction. At a cut start a fresh history for the cut formula, taking the first premise for a negative sign and the second for a positive sign. No other history is restarted unless its occurrence has ended.

No axiom can be reached. This gives an infinite branch by number recursion in the combined strategy. The finite-summary argument of Lemma~\ref{o:ram} applies using signs at recurrent unfoldings in place of eventual constancy of side. In detail the ordered priorities at unfoldings record the current side and the binder kind. For the dominant recurrent binder the side is constant on its returns after all smaller priorities have ceased, by positivity. Thus the same finite accepting-walk test suffices. The resulting progressing thread follows one of the stored histories continuously from its starting point. At dominant left $\mu$ or right $\nu$ it is a losing play for the designated player. This contradicts the retained strategy. The root is therefore true, which at an arithmetic conclusion is ordinary arithmetic truth for that fixed formula, provably in $\Tb$.
\end{proof}

This proves Theorem~\ref{o:arithbounds}. In particular the strict and positive circular systems already differ on a universal numerical sentence. The coded model argument in Proposition~\ref{o:diagonal} gives $\Tb\vdash\Con(\Ta)$, and second incompleteness excludes this from $\Ta$ if consistent.

\topic{What the computational bounds compare}
There are two distinct uses of a circular derivation here. In the typed calculus a cut against a numeral is run until it produces a numeral. In the first-order calculus a machine code occurs in an arithmetical formula and the derivation proves its totality. The common numerical calibration gives the following correspondence.
\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{.285\linewidth}p{.29\linewidth}p{.33\linewidth}@{}}
\toprule
Restriction on the proof & Functions represented by cuts & First-order numerical consequences\\\midrule
Strict, level zero & $\fn{\PA}$ & $\Pi^0_2$ consequences of $\PA$\\
Strict, level at most $n$ & $\fn{\ID_n}$ & $\Pi^0_2$ consequences of $\ID_n$\\
Strict, all finite levels & $\fn{\Ta}$ & $\Pi^0_2$ consequences of $\Ta$\\
Positive & $\fn{\Tb}$ & $\Pi^0_2$ consequences of $\Tb$\\
\bottomrule
\end{tabular}
\end{center}

For example, consider the level-one representation by a stream of subtrees. Reading the left column of conclusions gives a normalizing computation on each input numeral. Reading the right column allows one to assert the termination of a recursive index by an arithmetical proof. In passing from a numerical function to such an index one is free to choose a representative. Neither column implies a bound on the normalization length of every derivation computing that function.

\section{Open questions}
The level is a bound on the types used in one proof. A function can have implementations at many levels. Theorems~\ref{o:mainB} and \ref{o:mainC} compute classes after taking the union over all proofs satisfying the bound. There is no claim of an algorithm for finding the least level of an arbitrary program. Nor does agreement of numerical functions give normalization at all higher types by a particular reduction strategy.

Theorem~\ref{o:eps} separates the finite calculus with the literal ban from $\PA$ at numerical functions. Two different issues remain for the first level. One is whether finite proofs under a literal ban on arrows in fixed point bodies have the full strength of the circular stream implementation. The other is to classify a signature with a fixed finite list of allowed recursive types, where the full choice of intermediate sorts used in Theorem~\ref{o:mainB} is unavailable. For arithmetic, agreement on universal-existential consequences leaves the comparison at general intuitionistic end formulas open.

\end{document}